\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\ifdefined\XeTeXversion
\DeclareFontShape{T1}{lmr}{m}{n}{<->ec-lmr10}{}
\DeclareFontShape{T1}{lmr}{m}{it}{<->ec-lmri10}{}
\DeclareFontShape{T1}{lmr}{bx}{n}{<->ec-lmbx10}{}
\DeclareFontShape{T1}{lmr}{m}{sc}{<->ec-lmcsc10}{}
\input{ot1lmr.fd}
\DeclareFontShape{OT1}{lmr}{bx}{n}{<->rm-lmbx10}{}
\input{omllmm.fd}
\input{omslmsy.fd}
\input{umsa.fd}
\input{umsb.fd}
\DeclareFontShape{OT1}{lmr}{m}{n}{<->rm-lmr10}{}
\DeclareFontShape{OML}{lmm}{m}{it}{<->lmmi10}{}
\DeclareFontShape{OMS}{lmsy}{m}{n}{<->lmsy10}{}
\DeclareFontShape{U}{msa}{m}{n}{<->msam10}{}
\DeclareFontShape{U}{msb}{m}{n}{<->msbm10}{}
\fi
\usepackage[a4paper,textwidth=147mm,textheight=232mm,centering]{geometry}
\usepackage[hidelinks,pdfauthor={Xiyu Hu},pdftitle={Discrete fourth moments on elliptic paraboloids and incidences with rich flats}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}
\newcommand{\E}{\mathbb E}
\newcommand{\cE}{\mathcal E}
\newcommand{\cD}{\mathcal D}
\newcommand{\cB}{\mathcal B}
\newcommand{\cJ}{\mathcal J}
\newcommand{\cH}{\mathcal H}
\newcommand{\spn}{\operatorname{aff}}
\newcommand{\dir}{\operatorname{dir}}
\newcommand{\LL}{\lesssim_{\!L}}
\newcommand{\eps}{\varepsilon}

\allowdisplaybreaks[1]
\title[Discrete fourth moments and rich flats]{Discrete fourth moments on elliptic paraboloids and incidences with rich flats}
\author{Xiyu Hu}
\address{School of Mathematical Sciences, University of Chinese Academy of Sciences, China}
\email{hxypqr@mail.ustc.edu.cn}
\urladdr{https://orcid.org/0009-0007-4528-4309}
\dedicatory{In memory of Jean Bourgain}
\thanks{The author shares this manuscript on Hexagon in the hope that its ideas
will be useful to others. The text was generated primarily by AI.
The author has yet to fully appreciate the subtleties of the proof
and therefore makes no claim of priority.}
\begin{document}
\begin{abstract}
Let $A$ be a set of $N$ points in $\R^d$, $d\ge3$. We prove that the
additive energy of its lift to the elliptic paraboloid is at most
$C_dN^{3-2/d}(\log(2+N))^{C_d}$. The power of $N$ is attained by grids.
This gives the paraboloid case of the energy conjecture of Bourgain
and Demeter with a polylogarithmic loss and yields a weighted
discrete restriction estimate independent of separation. We count
rectangles by interchanging their two edge differences. A line
selected for the first difference limits the number of completions
after the hyperplane of the second difference has been specified.
The main incidence theorem bounds rich affine flats under simultaneous
upper bounds on sections of every lower dimension. Its proof uses
weighted projection from a common subflat and, for large weights,
a simultaneous extension of two affine spans.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

How many rectangles can be formed by $N$ points in $\R^d$?
The question changes character in dimension four. Three vertices of
a rectangle determine a right angle, and a right angle determines
the fourth vertex. In the plane and in three dimensions one can
count the angles and ignore whether the fourth vertex belongs to
the set. In four dimensions this procedure can cost a power of $N$.

Here is an example. Choose $M$ points $b$ on the unit circle in
$\operatorname{span}(e_1,e_2)$ and take
\[
 a=e_1+s e_3,\qquad c=-e_1+t e_4,\qquad 1\le s,t\le M
\]
with $s,t$ integral. All $M^3$ triples satisfy
$(a-b)\cdot(c-b)=0$. Yet the $M^3$ points $a+c-b$ are distinct,
and none belongs to the original set. The issue is how to retain
the constraint on this last vertex while counting the angles.

\subsection{The energy problem}
Put $F(x)=(x,|x|^2)$ and write $P^d=F(\R^d)$. For a nonempty finite
$A\subset\R^d$, let $N=|A|$ and define
\[
 \cE_A(w)=
 \sum_{\substack{a,b,c,e\in A\\F(a)+F(e)=F(b)+F(c)}}
 w_a w_e\overline{w_b w_c},\qquad E(A)=\cE_A(\mathbf 1).
\]
Thus $E(A)$ is the additive energy of $F(A)$. We count ordered
quadruples, including repetitions. The first $d$ coordinates force
$e=b+c-a$. Writing $b=a+u$ and $c=a+v$, we obtain
\begin{equation}\label{eq:polar}
 |a|^2+|a+u+v|^2-|a+u|^2-|a+v|^2=2u\cdot v.
\end{equation}
Consequently $E(A)$ is eight times the number of nondegenerate
unlabelled rectangles in $A$, plus $2N^2-N$.

In 2015 Bourgain and Demeter \cite{BD} proposed that the additive
energy of every finite $\Lambda$ on the paraboloid $P^{n-1}$ or the
sphere $S^{n-1}$ in $\R^n$, $n\ge4$, should satisfy
\begin{equation}\label{eq:bd}
 E_2(\Lambda)\lesssim_{n,\eps}
 |\Lambda|^{(3n-5)/(n-1)+\eps}\qquad(\eps>0).
\end{equation}
The precise reference is \cite[\S 2.4, (17), p.~10 of the arXiv version]{BD},
immediately after Question 2.12. Here $E_2$ denotes the ordinary
four-point energy. With $n=d+1$ their exponent is $3-2/d$.
More than a decade later, the distinction between a bound in terms
of the number of points and a bound at a given separation scale is
still central to this question.

\begin{theorem}\label{thm:main}
For each $d\ge3$ and every $A\subset\R^d$ of cardinality $N\ge1$,
\begin{align}
 E(A)&\le C_d N^{3-2/d}(\log(2+N))^{C_d},\label{eq:main}\\
 \cE_A(w)&\le C_d N^{1-2/d}(\log(2+N))^{C_d}
                \|w\|_{\ell^2(A)}^4.\label{eq:weighted}
\end{align}
The estimates hold for every definite quadratic polynomial in place
of $|x|^2$, with constants independent of its coefficients.
The powers of $N$ are best possible. For $d=3$ both logarithmic
factors may be omitted.
\end{theorem}

In particular, \eqref{eq:main} implies the paraboloid part of
\eqref{eq:bd}, since a fixed power of $\log(2+N)$ is
$O_{\eps,d}(N^\eps)$. The lower bound already follows by taking
$A=\{1,\ldots,m\}^d$. The first $d$ coordinates of a pair sum
take $O_d(m^d)$ values and the last coordinate has $O_d(m^2)$
possible integer values. Cauchy--Schwarz gives
\[
 E(A)\ge \frac{N^4}{|F(A)+F(A)|}\gtrsim_d m^{3d-2}.
\]
For a definite quadratic polynomial, an invertible linear change
of variables, a possible sign change and deletion of an affine
function reduce the assertion to \eqref{eq:polar}.

\subsection{Separation and discrete restriction}
For points on a bounded patch separated at scale $N^{-1/d}$,
Bourgain and Demeter deduced \eqref{eq:bd} from decoupling.
An arbitrary set of $N$ points may contain clusters at many
scales. Even after the diameter has been normalized, the minimum
distance can be smaller than every fixed power of $N^{-1}$.
The constant in \eqref{eq:weighted} is uniform over these sets.

To specify the analytic consequence, write $e(t)=\exp(2\pi i t)$ and
\[
 S_{A,w}(z)=\sum_{a\in A}w_a e(z\cdot F(a)).
\]
With $B_R=[-R,R]^{d+1}$, expansion of the fourth power yields
\begin{equation}\label{eq:mean}
 \lim_{R\to\infty}\frac1{|B_R|}\int_{B_R}|S_{A,w}(z)|^4\,dz
 =\cE_A(w).
\end{equation}
Indeed the normalized integral of each nonconstant character tends
to zero, and there are only finitely many terms. In particular the
fourth root of $\cE_A$ satisfies the triangle inequality. For
$A\subset\Z^d$ the mean equals the integral on $\T^{d+1}$ with
probability Haar measure. The corresponding discrete restriction
estimate is
\begin{equation}\label{eq:strichartz}
 \|S_{A,w}\|_{L^4(\T^{d+1})}
 \le C_d N^{(d-2)/(4d)}(\log(2+N))^{C_d}\|w\|_2 .
\end{equation}
There is no restriction on the diameter of the frequency support.
For arbitrary real frequencies the same bound holds for the fourth
root of the limiting mean in \eqref{eq:mean}. The radius required to
approximate the limit can depend on the configuration. All estimates
here concern exact additive relations.

\subsection{Earlier results}
The planar angle bound of Pach and Sharir \cite{PS} gives
$E(A)\lesssim N^2\log(2+N)$ for $d=2$, as used in \cite{BD}.
Herr and Kwak \cite{HK} obtained the sharp weighted periodic
estimate in two dimensions. We include a short entropy argument for
arbitrary real frequencies. In three dimensions the right-angle
theorem of Apfelbaum and Sharir \cite{AS} gives $E(A)\lesssim N^{7/3}$.
They also identified the cubic obstruction in four dimensions.
Bourgain and Demeter explicitly point out the resulting difficulty
for \eqref{eq:bd}. The higher-dimensional argument below addresses
the range $d\ge4$.

The distinction between the number of frequencies and their
diameter also occurs in the six-point problem for convex curves
studied by Cushman, Demeter and Wu \cite{CDW}. For four-point
energy, Jing and Wu \cite{JW} proved an $N^{2+\eps}$ bound on
irreducible algebraic surfaces in $\R^3$ of degree at least two,
with an additional factor measuring concentration on contained
lines. Their result includes the two-dimensional sphere. Our use
of the affine hyperplanes associated to a fixed difference is
specific to the quadratic graph and leaves the higher-dimensional
sphere problem separate.

\subsection{An incidence theorem}
We state the geometric estimate independently of the paraboloid.
A $k$-flat is an affine subspace of dimension $k$. Write
$w_Y(J)=|Y\cap J|$ for a finite set $Y$. Fix $0<\eta<1$.
A \emph{witness} on $J$ is a nonempty subset $Z\subset Y\cap J$
such that every proper subflat of $J$ contains at most $\eta|Z|$
of its points. Define $\cD_k(Y,s;\eta)$ to be the number of
$k$-flats admitting a witness of size at least $s$. The witness
need not exhaust the intersection. This distinction is useful after
removing a subflat or sampling a projected set.

Write $X\LL Y'$ when $X\le C(\log(2+n))^C Y'$ for the size
bound $n$ under discussion. In energy estimates replace $n$ by $N$.
Implicit constants and logarithmic exponents may depend on the fixed
dimensions and nonconcentration fractions. We use $\lesssim$ when no
logarithmic loss is allowed.

\begin{theorem}\label{thm:flat}
Let $Y$ have at most $n$ points in a real affine space of dimension
at least $k+1$. Suppose $m\ge2$ and
\begin{equation}\label{eq:caps}
 w_Y(J)\le m^{\max(2,j)}
 \qquad\text{for every $j$-flat $J$,}\quad 1\le j\le k.
\end{equation}
Let $1\le s\le n$, $r=n/s$, $A_k=\max(0,k-2)$, and put
\begin{align}
 U_{-1}(s)&=1/s,\qquad U_a(s)=\min(1,m^{a+2}/s)\quad (a\ge0),\notag\\
 \delta_k(r,s)&=\max_{-1\le a\le A_k} r^{-a} U_a(s).
 \label{eq:profile}
\end{align}
The maximum is over integers. Then
\begin{equation}\label{eq:flat}
 \cD_k(Y,s;\eta)\LL r^k\delta_k(r,s).
\end{equation}
In particular, if $m\le r\le m^2$ and $s\ge m^2$, then
\begin{equation}\label{eq:window}
 \cD_k(Y,s;\eta)\LL (n/s)^k\,m^2/s .
\end{equation}
\end{theorem}

For \eqref{eq:window}, the term $r/s$ is at most $m^2/s$ and
$r^{-a}U_a(s)\le (m/r)^a m^2/s$ for $a\ge0$. The usual
nondegenerate flat estimate of Szemer\'edi--Trotter and
Elekes--T\'oth \cite{ST,ET} is of order
$r^k(1+r/s)$. On the scale $n=m^d$, $k=d-1$, $s\asymp m^{d-2}$,
the factor $m^2/s$ saves $m^{d-4}$ over the term $r^k$.
Section~\ref{sec:example} gives a matching example on this scale.
The extra terms in \eqref{eq:profile} let us pass to smaller samples
for which the ratio of population to threshold may fall below $m$.

\subsection{Outline}
A rectangle has two pairs of parallel edges. We first fix one lifted
edge difference and select pairs of origins whose joining line
contains few other origins with that difference. We then exchange
the roles of the two edges. The other difference determines a
hyperplane. Once the hyperplane and the first edge are known, its
normal specifies precisely the line on which we imposed the
selection condition. This permits us to count a hyperplane once
even if many different normal lengths occur.

Section~\ref{sec:basic} proves the elementary incidence estimates.
Sections~\ref{sec:energy} and~\ref{sec:base} prove
Theorem~\ref{thm:main} assuming Theorem~\ref{thm:flat}.
The proof of the incidence theorem occupies
Sections~\ref{sec:inter}--\ref{sec:two}. Its main difficulty arises
when the common points of two hyperplanes lie mostly in a flat $F$
of high codimension. Projection from $F$ produces a weighted set.
If sampling its small weights does not suffice, a positive fraction
of the mass lies on intermediate flats containing $F$. We count one
such flat at moderate weights. At larger weights we count two, using
the same points to extend two smaller flats. This last step recovers
$F$ as an intersection.

\subsection*{Acknowledgments}
The author thanks Xiaochun Li for suggesting, in a comment on the
Gauss circle problem, that additive energy might be a more natural
quantity to study.

\subsection*{AI Statement}
The proposed proof grew out of the author's conversations with
\mbox{GPT-6.3}. Drawing on his own prior understanding of the additive
energy problem for elliptic paraboloids, the author asked how far one
could go by combining ideas from two papers with OpenAI's arithmetic
tensor geometry~\cite{ATG}. The discussions drew on the work of Adam
Cushman, Ciprian Demeter and Shukun Wu on three-fold additive energy on
convex curves~\cite{CDW} and that of Yangkendi Deng and collaborators
on sharp Strichartz estimates on the one-dimensional
torus~\cite{DFGGL}. Most of the text was generated by AI.

\section{Incidence preliminaries}\label{sec:basic}

We give the elementary geometric inputs, including the rich-flat
bound used in a quotient space later. All spaces are real.
For nonnegative quantities $u,v$, the notation $u\asymp v$ means
$u\lesssim v\lesssim u$. A dyadic size $b$ means membership in
$[b,2b)$, where $b$ runs over powers of two, possibly multiplied
by a common scale.

\subsection{Lines and short lists of completions}

\begin{lemma}\label{lem:st}
Among $n$ points the number of lines with at least $t\ge2$
points is $O(n^2/t^3+n/t)$. If $B$ has $b$ points and
no line contains more than $\lambda b$ of them, the number of ordered
pairs of distinct points of $B$ whose line contains more than
$K\ge2$ points of $B$ is at most
\begin{equation}\label{eq:badpairs}
 Cb^2(K^{-1}+\lambda).
\end{equation}
\end{lemma}

\begin{proof}
Here is the crossing argument for the Szemer\'edi--Trotter theorem
\cite{ST,Sz}. We may project generically to the plane, preserving
all incidences and noncollinear triples. On each of the $l$ rich
lines join consecutive points by straight segments. The resulting
simple graph has $e\ge l(t-1)$ edges and at most $l^2/2$ pairs
of edges crossing in their interiors. Write $X$ for the latter
count. Removing one edge for each crossing pair leaves a planar
graph, so $e\le 3n+X$. The planar bound follows from Euler's
formula by triangulating, or directly by adding edges up to a
triangulation with at most $3n-6$ edges when $n\ge3$.
Retain each vertex with probability $p$, independently. On the
induced drawing the expected numbers of vertices, edges and
crossing pairs are $pn,p^2e,p^4X$, respectively. In particular
$p^2e\le3pn+p^4X$. If $e>6n$, take $p=6n/e$ to get
$e^3\lesssim n^2 l^2$. Otherwise $l\lesssim n/t$. These give the
first assertion. For the second, sum
$O(b^2/u+bu)$ over dyadic populations $K\le u\le\lambda b$.
\end{proof}

\subsection{Projection, descent and extension}
We record the conventions behind the changes of dimension.
In counting $j$-flats with witnesses we may first project to
dimension $j+1$. Each counted flat is spanned by sample points.
A generic linear projection preserves the affine ranks of every
sample tuple up to the target dimension. For any fixed independent
tuple, loss of rank is given by the vanishing of minors, at least
one of which is a nonzero polynomial in the matrix entries.
There are only finitely many tuples. Thus the specified flats remain
distinct, their incidences with the sample are unchanged, and bounds
on populations of flats of dimension at most $j$ are preserved.
For the last assertion, more points than allowed in a projected
$i$-flat would already have had affine rank at most $i+1$ before
projection.

We also project away from a flat $F$. In homogeneous coordinates,
quotient the vector space by the linear span representing $F$,
and projectivize. Points outside $F$ have the same image exactly
when together with $F$ they span the same flat of dimension
$\dim F+1$. Flats containing $F$ correspond bijectively to the
appropriate subspaces of the quotient. We can choose affine charts
containing all the finitely many points under consideration, by
avoiding a finite union of proper subspaces in the dual space.

Fix a small $\beta>0$. Starting with a flat $J$, descend to a
hyperplane within it whenever that hyperplane contains more than
a fraction $\beta$ of the current full intersection. In dimension
at most $k$ this stops at a flat $L$ with
\begin{equation}\label{eq:descent}
 w_Y(L)\ge\beta^k w_Y(J),\qquad
 w_Y(K)\le\beta w_Y(L)\quad(K\subsetneq L).
\end{equation}
Only affine subflats are meant in such inclusions. For large enough
initial population the terminal dimension is positive.

Suppose $J$ is a $k$-flat with a witness of size at least $s$.
For any fixed $j$-flat $L\subset J$ the number of possible $J$
through $L$ is at most
\begin{equation}\label{eq:extend}
 \left(\frac{n}{(1-\eta)s}\right)^{k-j}.
\end{equation}
Indeed we can extend $L$ to $J$ by an ordered tuple of $k-j$
witness points. Each point can be chosen in at least $(1-\eta)s$
ways outside the current span. Each tuple determines $J$ uniquely.

\begin{proposition}\label{prop:et}
For $j\ge1$, $1\le s\le n$ and $0<\eta<1$, one has
\begin{equation}\label{eq:et}
 \cD_j(Y,s;\eta)\lesssim_{j,\eta}
 \cB_j(n,s):=\frac{n^{j+1}}{s^{j+2}}+\frac{n^j}{s^j}
 =r^j(1+r/s),\qquad r=n/s.
\end{equation}
There is no section hypothesis in this estimate.
\end{proposition}

\begin{proof}
We derive the required form of the nondegenerate hyperplane
estimate \cite{ET} from Lemma~\ref{lem:st}. At bounded $s$ the
count by spanning $(j+1)$-tuples suffices. Dimension one follows
from the line bound. Assume the assertion in all smaller dimensions.

First count flats $J$ for which the full sample of size $b\ge s$
has at most $\beta b$ points in any proper subflat. Choose $K$
large and then $\beta$ small, with $\beta\le 1/(8K)$.
By \eqref{eq:badpairs}, at least $b/4$ points $p$ of that sample
each have at least $b/4$ neighbours joined to $p$ by lines of
population at most $K$ in the sample. This follows by making the
number of excluded ordered pairs, including the diagonal, at most
$b^2/4$. Project away from each such $p$. The image of $J$
is a $(j-1)$-flat containing at least $b/(4K)$ distinct directions.
Every proper subflat of the image lifts to a proper subflat of $J$
through $p$, so it contains at most $\beta b$ of those directions.
They form a witness with fraction $1/2$.

For fixed $p$ the projected ground set has at most $n$ points,
and the images of the flats through $p$ are distinct. Counting
$(p,J)$ by induction and dividing by the number of choices of $p$
bounds the number of $J$ by
\[
 O\big((n/s)\cB_{j-1}(n,s/(4K))\big)=O(\cB_j(n,s)).
\]
For a general witness apply \eqref{eq:descent}. In each terminal
dimension $i$ use the full-intersection bound just proved if $i=j$
and the induction hypothesis otherwise. By \eqref{eq:extend} the
cost is $O((n/s)^{j-i}\cB_i(n,\beta^j s))=O(\cB_j(n,s))$.
\end{proof}

\section{From rich hyperplanes to fourth moments}\label{sec:energy}

We prove Theorem~\ref{thm:main} using Theorem~\ref{thm:flat}.
The two starting dimensions are treated in
Section~\ref{sec:base}. In this section $d\ge4$, $N=m^d$, and $m$
need not be an integer. We can take $m$ sufficiently large depending
on $d$, since $E(A)\le N^3$.

\subsection{Two descriptions of a rectangle}
For a finite set $B\subset\R^d$ and a nonzero difference
$V=(h_V,z_V)$ of points of $F(B)$ define
\begin{align}
 Y_V&=\{x\in B:x+h_V\in B,\ F(x+h_V)-F(x)=V\},\qquad b_V=|Y_V|,
 \label{eq:fibre}\\
 H_V&=\{x:2x\cdot h_V=z_V-|h_V|^2\}.\label{eq:plane}
\end{align}
The underlying set $B$ will always be specified. We have
$h_V\ne0$, $Y_V\subset H_V$, and
\begin{equation}\label{eq:sum}
 E(B)=|B|^2+\sum_{V\ne0}b_V^2,\qquad
 \sum_{V\ne0}b_V=|B|(|B|-1).
\end{equation}
A term in $b_V^2$ is an array
\[
 \begin{pmatrix}x& y\\ x'& y'\end{pmatrix}
 =
 \begin{pmatrix}x& x+h_V\\ x'& x'+h_V\end{pmatrix},
 \qquad x,x'\in Y_V .
\]
If $x\ne x'$, the transposed description has nonzero label
\begin{equation}\label{eq:transpose}
 U=F(x')-F(x)=F(y')-F(y),\qquad x,y\in Y_U.
\end{equation}
Both descriptions recover the ordered array. Call the array
\emph{selected} if $x\ne x'$ and the line through $x,x'$ contains
at most $K$ points of $Y_V$, for a fixed $K$.

\begin{lemma}\label{lem:complete}
For each fixed hyperplane $P$ and ordered pair $x,y\in P\cap B$,
at most $K$ selected arrays have $H_U=P$ and first row $(x,y)$.
\end{lemma}

\begin{proof}
The first row gives $V$. By \eqref{eq:plane} the unknown $x'$ lies
in
\[
 Y_V\cap\big(x+(\dir P)^\perp\big),
\]
where $\dir P$ is the subspace parallel to $P$. If a selected
array exists, this is exactly the intersection bounded in the
selection rule. Each $x'$ fixes both $U$ and $y'$. In particular
we pay no factor for the number of possible normal lengths.
\end{proof}

\subsection{The residual set}
Suppose $|B|\le N$ and
\begin{equation}\label{eq:residual}
 |B\cap J|\le m^j\qquad(2\le j<d,\ \dim J=j).
\end{equation}
Let $T=C_0m^{d-2}$. By \eqref{eq:sum}, labels with $b_V<T$
contribute at most $TN^2$. For each other $V$, a line contains at
most $m^2\le b_V/C_0$ points of $Y_V$. Lemma~\ref{lem:st}, with
$C_0$ and $K$ sufficiently large, shows that at least half the
$b_V^2$ pairs give selected arrays.

Among the selected arrays, those with $b_U<T$ cost at most $TN^2$
by transposition. For the remainder use Lemma~\ref{lem:complete},
summing over distinct hyperplanes. We have proved
\begin{equation}\label{eq:resest}
 E(B)\le N^2+3TN^2+2K
 \sum_{\substack{P\text{ hyperplane}\\ |B\cap P|\ge T}} |B\cap P|^2.
\end{equation}
A hyperplane in the sum has at most $m^{d-2}$ points in every
proper subflat, so the full intersection is a witness with fraction
$1/2$. For dyadic $s=T,2T,\ldots$ up to $m^{d-1}$, the ratio
$N/s$ is between $m$ and $m^2$. Hence \eqref{eq:window}, applied
with $k=d-1$, gives
\begin{equation}\label{eq:critical}
 \sum_{P:\,|B\cap P|\ge T}|B\cap P|^2
 \LL \sum_s s^2 (N/s)^{d-1}\frac{m^2}{s}
 = m^{3d-2}\sum_s (s/m^{d-2})^{2-d}
 \lesssim m^{3d-2}.
\end{equation}
The last sum is geometric. Since $TN^2=C_0m^{3d-2}$, this proves
\eqref{eq:main} for the residual set, with the original $N$.

\subsection{Removing large sections}
For the induction assume the unweighted estimates in all lower
dimensions starting at two. We allow the factor $\log(2+N)$ in
the planar estimate. For each $j=2,\ldots,d-1$ in
order, remove a largest current $j$-flat section as long as its
size exceeds $m^j$. Subsequent removals cannot increase any section.
Thus the final remainder satisfies \eqref{eq:residual}.

Group the removed pieces $X$ by dimension $j$ and dyadic size
$k\le |X|<2k$. Write $B$ for the union of one group. Every $j$-flat
contains fewer than $2k$ points of $B$, since at the first removal
of this group all of $B$ was present and a largest section was
chosen. For a piece $X$ let $W$ be the direction space of its
$j$-flat, and split $B$ into the nonempty sections $B_i$ on
individual translates of $W$.

Write $f_D=S_{D,\mathbf 1}$ and let $\|\cdot\|_p$ on the finite
sums below denote the normalized limiting mean norm as in
\eqref{eq:mean}, for $p=2,4$. Put $r_D(U)=
\#\{(x,y)\in D^2:F(y)-F(x)=U\}$, now including $U=0$.
Orthogonality gives
\[
 \|f_X f_B\|_2^2=\sum_U r_X(U)r_B(U)
 =\sum_i\sum_U r_X(U)r_{B_i}(U).
\]
Indeed the first $d$ coordinates of each difference from $X$
belong to $W$, so any representation by points of $B$ uses just
one translate. On a $j$-flat the squared norm in orthonormal
coordinates differs from the $j$-variable squared norm by an affine
function. Cauchy--Schwarz and induction give
\begin{align*}
 \|f_Xf_B\|_2^2
 &\le E(X)^{1/2}\sum_i E(B_i)^{1/2}\\
 &\LL k^{3/2-1/j}\sum_i |B_i|^{3/2-1/j}
 \lesssim N k^{2-2/j}.
\end{align*}
Here $3/2-1/j\ge1$. There are at most $N/k$ pieces. The triangle
inequality, applied to $f_B^2=\sum_X f_X f_B$, gives
\[
 E(B)^{1/2}\LL N^{3/2} k^{-1/j}.
\]
After taking square roots, summation over $k>m^j/2$ costs a
geometric series. Summing over $j$ and adding the residual fourth
norm gives $E(A)^{1/4}\LL N^{3/4}m^{-1/2}$. This is
\eqref{eq:main}.

\subsection{General coefficients}
Order the coefficients by decreasing absolute value. On the block
of ranks $k,\ldots,2k-1$, truncated at $N$, the largest magnitude
is at most $\|w\|_2/\sqrt k$. Applying the unweighted bound to
the block and taking absolute values in the expansion bounds its
fourth norm by
\[
 C_d(\log(2+N))^{C_d} k^{(1-2/d)/4}\|w\|_2.
\]
For $d>2$ this sums geometrically over dyadic $k$. Thus
\eqref{eq:weighted} follows with no further logarithmic loss.

\section{The two starting dimensions}\label{sec:base}

\subsection{The plane}
We give a weighted version of the two-dimensional input. This also
explains why a logarithm should occur at $d=2$. All logarithms in
the entropy formula are natural.

\begin{proposition}\label{prop:entropy}
For $A\subset\R^2$ finite and $\|w\|_2=1$, put $\mu_x=|w_x|^2$.
With $0\log0=0$ one has
\[
 \cE_A(w)\le 2-\sum_x\mu_x^2+4\cH(\mu),
 \qquad \cH(\mu)=-\sum_x\mu_x\log\mu_x.
\]
In particular $E(A)\le N^2(2+4\log N)$.
\end{proposition}

\begin{proof}
Take absolute values. The two degenerate matchings contribute
$2-\sum_x\mu_x^2$. Denote the remaining sum by $L(\mu)$, with
weight $(\mu_a\mu_b\mu_c\mu_e)^{1/2}$ for each ordered rectangle.
Fix $\rho>0$ and maximize $L-(4+\rho)\cH$ on the probability
simplex. At a maximizer let $p_x=x-\sum_y\mu_y y$ and
$V=\sum_x\mu_x|p_x|^2$.

Choose $Z$ uniformly from $\{\pm\sqrt2 e_1,\pm\sqrt2 e_2\}$
and put $\mu'_x=\mu_x(1+tZ\cdot p_x)$. For all sufficiently small
$|t|$ these are probability measures of the same support. The
linear terms vanish after averaging, and the coefficient of $t^2$
in $\E\cH(\mu')$ is $-V/2$. Since $\E ZZ^{\mathsf T}=I$, the
relative coefficient for the weight of a rectangle $a+e=b+c$ is
\begin{equation}\label{eq:variation}
 \frac18|p_a+p_b+p_c+p_e|^2
 -\frac14\big(|p_a|^2+|p_b|^2+|p_c|^2+|p_e|^2\big)
 =\frac{p_a\cdot p_e+p_b\cdot p_c}{2}.
\end{equation}
For instance the left side follows by expanding each square root
to order two. The equality uses $p_a+p_e=p_b+p_c$.

Let $P_u$ denote orthogonal projection onto $u^\perp$. For
$u=b-a$, $v=c-a$, we have $P_u+P_v=I$ in the plane.
The $P_u$ part on the right of \eqref{eq:variation} is
$P_up_a\cdot P_up_c$, since projections of the two endpoints of
each $u$-edge coincide. Group by $U=F(b)-F(a)$ and put
$z_a=\sqrt{\mu_a\mu_{a+u}}P_up_a$ within this group. Its total
contribution is
\[
 \sum_{\substack{a,c\in Y_U\\a\ne c}} z_a\cdot z_c
 =\left|\sum_{a\in Y_U}z_a\right|^2-\sum_{a\in Y_U}|z_a|^2 .
\]
Over all $U\ne0$ the subtractions total at most
$\sum_a\mu_a|p_a|^2\sum_b\mu_b=V$. The $P_v$ part has the same
bound. Thus the expected change of the maximized functional has
quadratic coefficient at least $-2V+(4+\rho)V/2=\rho V/2$.
Maximality forces $V=0$, so the maximum occurs at a point mass
and is zero. Letting $\rho$ decrease to zero proves the claim.
\end{proof}

\subsection{Three parameters}
We include a proof of the starting estimate that uses only
Section~\ref{sec:basic}. Take $B=A\subset\R^3$, $N=m^3$,
$T=C_0m$ and fix a small constant $\lambda>0$. Labels of multiplicity
below $T$ in either direction cost at most $2TN^2$, with at most
$2N^2$ further arrays having a zero edge.

For a label $V$ with $b_V\ge T$, suppose that a line $\ell$ contains
at least $\lambda b_V$ points of $Y_V$. Assign $V$ to one such
line. It lies in $H_V$ if $C_0$ is large enough. For fixed $\ell$
and fixed endpoint $y$, the origin $x\in\ell$ of any assigned edge
must be the orthogonal projection of $y$ onto $\ell$, since
$h_V\perp\dir\ell$. Thus $V$ is determined. Writing
$k_\ell=|A\cap\ell|$, we get
\[
 \sum_{V\mapsto\ell}\lambda b_V\le N,\qquad
 b_V\le k_\ell/\lambda .
\]
Lemma~\ref{lem:st} gives, by dyadic summation,
\begin{equation}\label{eq:long}
 \sum_{\ell:\, k_\ell\ge cT} k_\ell
 \lesssim_c N^2/T^2+N\log(2+N)\lesssim_c N^{4/3}
\end{equation}
for each fixed $c>0$ used below and sufficiently large $C_0$.
The assigned labels therefore contribute $O_\lambda(N^{7/3})$.
This applies in either direction.

For the other labels discard arrays failing the line selection
in Section~\ref{sec:energy}. Apart from zero edges, this costs
$C(\lambda+K^{-1})E(A)$ by \eqref{eq:badpairs}. For every plane
$P=H_U$ with a line carrying at least half its sample choose one
such line $\ell_P$. Discard the arrays having both $x,y\in\ell_P$.
For an unassigned $U$ this costs at most $\lambda^2 b_U^2$, since
$x,y\in Y_U$. Choosing $\lambda$ small, then $K$ large and finally
$C_0$ large, the two errors together are at most $E(A)/2$.

It remains to count $P,x,y$. Planes without a designated line have
a witness given by their whole intersection. By
Proposition~\ref{prop:et} their cost for dyadic sizes $s\ge T$ is
\[
 \lesssim \sum_{s\le N} s^2(N^3/s^4+N^2/s^2)
 \lesssim N^3/T^2+N^2\log(2+N)\lesssim N^{7/3},
\]
where the sum starts at $T$. For the other planes, given the
designated line, at least one of the two points is off it and
determines the plane. The other has at most $2k_{\ell_P}$ choices.
Summing $O(Nk_\ell)$ over lines with $k_\ell\ge T/2$ uses
\eqref{eq:long}. Lemma~\ref{lem:complete} bounds the completion
multiplicity in both cases. Absorption proves $E(A)\lesssim N^{7/3}$,
as required.

\section{Common subflats and the incidence induction}\label{sec:inter}

We now prove Theorem~\ref{thm:flat}. The proof from this point
through Section~\ref{sec:two} is independent of the energy
estimates. Use the notation
\[
 r=n/s,\qquad q=s/r=s^2/n,\qquad D=\#\cJ ,
\]
where $\cJ$ is a family of $k$-flats to be specified.
The parameter $q$ is a lower bound for the average common
population of two members of this family, allowing repetitions.

\subsection{Parameters and reductions}
When $m$ is fixed, the two features of \eqref{eq:profile} used
repeatedly are
\begin{equation}\label{eq:rules}
 \delta_i(r,s)\le\delta_k(r,s)\quad(i\le k),
 \qquad
 U_a(t)\le\max(1,s/t)U_a(s)\quad(t>0).
\end{equation}
Each summand $r^{k-a}U_a(s)$ in the maximum defining
$r^k\delta_k(r,s)$ is nonincreasing in $s$ at fixed $n$.
Multiplication of a size or ratio by fixed positive constants only
changes the bounds by constant factors. In the estimates below, a
ratio comparable to one may be replaced by one. For example, for
a subsample of at most $2s$ points and a threshold comparable to
$Kq$, we use $r/K$ as the ratio, suppressing fixed factors.

The proof is by induction on $k$, for every fixed witness fraction
$0<\eta<1$. For $q\le C_0$ or $s\le C_0m^2$, the terms $r/s$
and $U_0(s)$ in the maximum absorb the bound
$r^k(1+r/s)$ of Proposition~\ref{prop:et}. This includes the
nonempty cases for $k=1,2$. At higher dimensions assume the
theorem in all smaller dimensions.

It suffices to prove the estimate for a family $\cJ$ with
\begin{equation}\label{eq:full}
 s\le w_Y(J)<2s,\qquad
 w_Y(J')\le\beta s\quad (J'\subsetneq J,\ J\in\cJ),
\end{equation}
where $\beta$ is a sufficiently small dimensional constant.
Indeed, descend from each original flat using \eqref{eq:descent}
with fraction $\beta/2$. The terminal flat has at least a fixed
multiple of the original threshold. At its dyadic size $t$ it
satisfies \eqref{eq:full} with $s$ replaced by $t$. If its dimension
is $i<k$, apply induction, and if $i=k$, use the full-intersection
estimate being proved. For each terminal flat the extension factor
is $O(r^{k-i})$ by \eqref{eq:extend}, using the original witness.
Equation~\eqref{eq:rules} and monotonicity give the desired bound
after summing the dyadic sizes. Bounded thresholds are already
covered by Proposition~\ref{prop:et}.

We may thus assume $k\ge3$ and
\begin{equation}\label{eq:large}
 q>C_0,\qquad s>C_0 m^2,
\end{equation}
with $C_0$ sufficiently large depending on the fixed fractions and
dimensions. In particular all subsequent descents from populations
$\gtrsim q$ stop in positive dimension. Work in dimension $k+1$
by generic projection. Since $s\le m^k$ in a nonempty family,
the term $a=k-2$ gives
\begin{equation}\label{eq:r2}
 r^k\delta_k(r,s)\ge r^2 .
\end{equation}

\subsection{Counting intersections}
By Cauchy--Schwarz applied to the numbers of members through each
sample point,
\begin{equation}\label{eq:cauchy}
 D^2q\le\sum_{J,J'\in\cJ}w_Y(J\cap J').
\end{equation}
The diagonal contributes at most $2Ds$. Distinct pairs with fewer
than $q/4$ common points contribute at most $D^2q/4$.
In every other intersection descend as in \eqref{eq:descent} to a
flat $F$ of dimension $1\le i\le k-1$ with a fixed fraction of the
common points and with at most $\gamma w_Y(F)$ points in each
proper subflat, where $0<\gamma<1/8$ is fixed. Make one such
assignment per pair. Group the assigned flats by $i$ and
\begin{equation}\label{eq:groups}
 S\le w_Y(F)<2S,\quad S=yq,\qquad
 h\le\#\{J\in\cJ:F\subset J\}<2h .
\end{equation}
Here $S,h$ are dyadic, $y\gtrsim1$, $y\le 2r$ and $h\ge2$.
If $\mathcal F$ is the family of different $F$ in a group, that
group contributes at most $CSh^2|\mathcal F|$ to
\eqref{eq:cauchy}. All multiplicities are polynomially bounded
in $n$ because each flat counted is spanned by sample points.
Each fixed finite list of dyadic choices thus costs at most a fixed
power of $\log(2+n)$.

\subsection{Intersections of dimension \texorpdfstring{$k-1$}{k-1}}
In this case $h\lesssim r$, since the $J$ containing $F$ are
disjoint off $F$, each with at least $(1-\beta)s$ points there.
Counting $F$ inside each $J$ by induction gives
\[
 |\mathcal F|\LL (D/h)B,\qquad
 B=(r/y)^{k-1}\delta_{k-1}(r/y,yq).
\]
We also have $|\mathcal F|\lesssim D^2/h^3+D/h$.
Indeed, in projective dual space the $J$ give $D$ points, while
the hyperplanes containing a fixed $(k-1)$-flat form a line.
Different $F$ give different lines and Lemma~\ref{lem:st} applies.
Taking the geometric mean of the first estimate and the first
dual term, and retaining the second dual term, gives
\begin{equation}\label{eq:dual}
 Sh^2|\mathcal F|\LL
 D^{3/2}S\sqrt B+DS h .
\end{equation}
If this group contributes at least $D^2q$ divided by a fixed
power of the logarithm and a constant, then
\[
 D\LL y^2 B+yh\lesssim y^2 B+r^2.
\]
For each $-1\le a\le k-3$, the ratio of the term indexed by $a$
in $y^2B$ to $r^{k-a}U_a(s)$ is bounded by
\[
 \frac{y^{3-k+a}}{r}\frac{U_a(yq)}{U_a(s)}
 \lesssim y^{2-k+a}\lesssim1.
\]
Here \eqref{eq:rules} gives a factor $O(r/y)$. Together with
\eqref{eq:r2} this handles the group.

\subsection{Smaller intersections}
For $1\le i\le k-2$ set
\begin{equation}\label{eq:H}
 l=k-i,\qquad h=r^{l-1}H.
\end{equation}
By \eqref{eq:extend} there are $O(r^l)$ members containing $F$,
so $H\lesssim r$. For these groups we bound their contribution
divided by $D q r^k$, aiming at $\delta_k(r,s)$ up to logarithms.

Fix a large dimensional $C_1$. If $H\le C_1y$, count $F$ inside
each $J$ by induction and pay $h$ for the other member. The
normalized contribution is at most a logarithmic factor times
\begin{equation}\label{eq:smallH}
 \frac{Sh}{q r^k}(r/y)^i\delta_i(r/y,yq)
 =\frac{H}{r y^{i-1}}\delta_i(r/y,yq).
\end{equation}
For a term indexed by $a$ divide by $r^{-a}U_a(s)$ and use
\eqref{eq:rules}. The ratio is $O(Hy^{a-i})=O(1)$, because
$a\le A_i\le i-1$. This includes $i=1$. We treat $H>C_1y$ next.

\section{Weighted projection from a common flat}\label{sec:project}

Keep a group \eqref{eq:groups} fixed, with $1\le i\le k-2$ and
$H>C_1 y$. For one $F$ in the group, quotient projective
$(k+1)$-space by $F$. In vector coordinates the dimensions are
$k+2$ and $i+1$, so the quotient has projective dimension
$l=k-i$. Each member $J$ containing $F$ gives a distinct
hyperplane. Each sample point outside $F$ gives a quotient point,
which represents the $(i+1)$-flat $G$ spanned by that point and
$F$. Give it weight
\[
 w(G)=w_Y(G)-w_Y(F).
\]
The positive weights sum to at most $n$. On a hyperplane
corresponding to $J$ they sum to $w_Y(J)-w_Y(F)$, between
$(1-\beta)s$ and $2s$. Every proper subflat of that hyperplane
has weight at most $\beta s$ by lifting and using \eqref{eq:full}.
In particular each individual weight on it is at most $\beta s$.

\begin{lemma}\label{lem:heavy}
There is a dimensional $\eps>0$ such that, if $C_1$ is sufficiently
large, at least half the members through $F$ satisfy
\begin{equation}\label{eq:good}
 \sum_{\substack{F\subset G\subset J\\ w(G)\ge\eps H q}} w(G)
 \ge s/4.
\end{equation}
The sum runs over $(i+1)$-flats.
\end{lemma}

\begin{proof}
Put $z=\eps Hq$ and $p=s/z=r/(\eps H)$. Since $H\lesssim r$,
we can ensure that $p$ exceeds any fixed dimensional threshold
by taking $\eps$ small. Suppose that at least half the hyperplanes
have weight at least $s/2$ on points of weight less than $z$.
Select each such light point independently with probability $w(G)/z$,
making a single selection for the entire quotient.

For any one of the indicated hyperplanes let $X$ count ordered
$l$-tuples of selected points spanning it and let $M$ count its
selected points. At every step of choosing a spanning tuple the
light weight outside the current proper span is at least
$(1/2-\beta)s$. The sum of the products of weights over spanning
tuples is therefore at least $((1/2-\beta)s)^l$. Consequently
\[
 \E X\gtrsim p^l,\qquad
 \E X^2\le \E M^{2l}\lesssim p^{2l}.
\]
For the second estimate, expand the power according to the number
$j$ of distinct points in the tuple. The sum of products of
selection probabilities over ordered distinct $j$-tuples is at
most $(2p)^j$.

By Cauchy--Schwarz, the event $X\ge(\E X)/2$ has probability at
least $(\E X)^2/(4\E X^2)$. Combining this with
$\E M\le2p$ and Markov's inequality, we have probability bounded
below that $X\ge cp^l$ and $M\le Cp$. On this event every proper
subflat misses at least
\[
 \frac{cp^l}{l(Cp)^{l-1}}
\]
selected points, since each spanning tuple leaves it. Thus the
sample on this hyperplane is a witness of size $\gtrsim p$ with
a fixed fraction strictly less than one.

The expected number of successful hyperplanes is $\gtrsim h$.
The expected total sample size is at most $n/z$. Since fewer than
$2h$ hyperplanes are considered, outcomes with total size greater
than $C'n/z$ contribute at most $2h/C'$ to the first expectation.
Some outcome has $O(n/z)$ points and $\gtrsim h$ successes.
By Proposition~\ref{prop:et},
\[
 h\lesssim \cB_{l-1}(C'n/z,cp)
 \lesssim r^{l-1}(1+r/p)=r^{l-1}(1+\eps H).
\]
The constants here are independent of $\eps$ and $H$.
In view of \eqref{eq:H}, first taking $\eps$ small and then
$C_1$ large gives a contradiction. Since the total weight on
each hyperplane is at least $(1-\beta)s$, this proves the lemma.
\end{proof}

Call $(J,F)$ good if it satisfies \eqref{eq:good}. We may replace
$Sh^2|\mathcal F|$ by an upper bound of the form
\begin{equation}\label{eq:convert}
 CSh\sum_{J\in\cJ}\#\{F\in\mathcal F:(J,F)\text{ is good}\}.
\end{equation}
Indeed each $F$ has at least $h/2$ good partners. Call the $G$
appearing in \eqref{eq:good} heavy. For each good pair at least
$s/8$ weight is carried by one of the two classes
\begin{equation}\label{eq:cut}
 w(G)\le q\sqrt{ry},\qquad w(G)>q\sqrt{ry}.
\end{equation}
We split by actual weight before passing to dyadic ranges
$Kq\le w(G)<2Kq$. Throughout,
\begin{equation}\label{eq:K}
 H\lesssim K,\qquad K\lesssim r,\qquad K\ge C_2 y,\qquad
 w_Y(G)\asymp Kq .
\end{equation}
Here $C_2$ can be any required fixed constant by increasing $C_1$.
In the first class $K^2\le ry$ and in the second $K^2>ry/4$.

For each intermediate flat $G$, perform a descent
\eqref{eq:descent} using its full sample, with choices depending
only on $G$. The resulting flat $L$ of dimension $j$ has
\begin{equation}\label{eq:L}
 1\le j\le i+1,\qquad w_Y(L)\asymp Kq,\qquad L\not\subset F .
\end{equation}
The last property follows by taking $C_2$ so large that the
population retained exceeds $2S$. Hence $\spn(L\cup F)=G$.
For fixed $J$, the number of possible $L$ at this scale and
dimension satisfies
\begin{equation}\label{eq:outer}
 \#\{L\}\LL (r/K)^j\delta_j(r/K,Kq)
\end{equation}
by induction in $Y\cap J$, since $j\le i+1<k$.
Every subsample inherits the section bounds. The parameters
in the proof may be fixed in order. First take $\gamma,\beta$
small, in particular $\beta<1/(32k)$, then fix the descent
fractions and $C_2$, then choose $\eps$ and $C_1$ as above.
The initial thresholds can be taken large enough for all descents.

\section{One intermediate flat}\label{sec:one}

Consider the good pairs receiving at least $s/8$ heavy weight
in the first class of \eqref{eq:cut}. For fixed $J$ and fixed
$K$, count all chains $F\subset G\subset J$ at this scale.
In summing this count over $K$ we can multiply by $C K/r$,
since $w(G)/s<2K/r$ and each pair receives the stated total weight.
We keep the terminal dimension $j$ in \eqref{eq:L} fixed as well.

\subsection{The extension cost}
We first treat $j\le i$. For a given $L$ and $G$ let $u$ be
the minimum number of sample points of $G$ outside an $i$-flat
in $G$ that contains $L$. The minimum exists since the quantities
are integers. None of these $i$-flats can equal $F$, by
\eqref{eq:L}. Each therefore misses at least $(1-\gamma)w_Y(F)$
points of $F$. Thus
\[
 S\lesssim u\lesssim Kq .
\]
Group $u/S$ in a dyadic range $[e,2e)$, so $1\lesssim e\lesssim K/y$.

There are at least $u^{i+1-j}$ ordered ways to complete $L$ to $G$
by sample points. Every intermediate proper span lies in an
$i$-flat of $G$ through $L$, and at least $u$ points remain
available outside it. The points are chosen from $Y\cap J$,
so for fixed $L$ there are $O((s/(eS))^{i+1-j})$ possible $G$.
For each $G$ choose a minimizing $i$-flat, independently of $F$.
The points of $F$ outside that flat give a witness of size
$\gtrsim S$ among fewer than $2eS$ points. In fact their fraction
in any proper subflat is at most $\gamma/(1-\gamma)$.
Thus $\#\{F\}\LL e^i\delta_i(e,yq)$.

Combining these factors with \eqref{eq:outer}, we obtain the
following upper bound, up to logarithms, for the chain count
\begin{align}
 & (r/K)^j\delta_j(r/K,Kq)
      \left(\frac{r}{ey}\right)^{i+1-j} e^i\delta_i(e,yq)
 \notag\\
 &\qquad =
 (r/K)^{i+1}(K/y)^i\delta_j(r/K,Kq)
       (ey/K)^{j-1}\delta_i(e,yq).
 \label{eq:chain}
\end{align}
When $j=i+1$ we have $L=G$. The right side is still valid
with $e=K/y$, by counting $F$ directly on $G$ using induction. For $j\le i$, each term in
$e^{j-1}\delta_i(e,yq)$ is proportional to $e^{j-1-b}$ for some
index $b$. Its maximum occurs within a fixed factor of an endpoint,
regardless of the sign of $j-1-b$. Since $\delta_i(1,yq)\le1$,
the last two factors in \eqref{eq:chain} cost at most a constant
times
\[
 \max\big\{(y/K)^{j-1},\ \delta_i(K/y,yq)\big\}.
\]
Only the second entry is needed for $j=i+1$.

\subsection{Comparison with the target}
Multiply \eqref{eq:chain} by $K/r$, by $D$ for the choice of $J$
and by $Sh$ in \eqref{eq:convert}. On division by $Dqr^k$ the
expression to be bounded, up to logarithms, becomes
\begin{equation}\label{eq:onecost}
 \frac{H}{r y^{i-1}}\,\delta_j(r/K,Kq)
  \max\big\{(y/K)^{j-1},\ \delta_i(K/y,yq)\big\}.
\end{equation}
We verify that this is $O(\delta_k(r,s))$.
For the outer factor fix an index $-1\le a\le A_j$. We use
\begin{equation}\label{eq:outercomp}
 U_a(Kq)\lesssim(r/K)U_a(s),\qquad H\lesssim K,
 \qquad K^2\le ry .
\end{equation}

\emph{The first endpoint.}
Here $j\le i$. Dividing the term in \eqref{eq:onecost} by
$r^{-a}U_a(s)$ and using \eqref{eq:outercomp} gives at most
a constant times
\[
 K^{a-j+1}y^{j-i}\lesssim1,
\]
since $a\le j-1$, $K\gtrsim1$ and $y\gtrsim1$.

\emph{The second endpoint, $a\le b$.}
Let $-1\le b\le A_i$ be the inner index. Using $U_b(yq)\le1$,
the same comparison with $r^{-a}U_a(s)$ gives
\[
 K^{a-b}y^{b-i+1}\lesssim1 .
\]
This covers $a=b=-1$ as well as $b=i-1$ when $i=1$.

\emph{The second endpoint, $a>b=-1$.}
Now $a\ge0$, so the individual outer term $(K/r)^a U_a(Kq)$
is bounded. The inner term is $K/(y^2q)$. Their contribution to
\eqref{eq:onecost} is at most
\[
 C\frac{K^2}{r y^{i+1}q}\lesssim 1/q=r/s\le\delta_k(r,s).
\]

\emph{The second endpoint, $a>b\ge0$.}
Here $i\ge2$, since $i=1$ forces $j\le2$ and hence $a\le0$.
In particular $b\le i-2$. We split according to $r$.

If $r\le m$, use the index $b+1$ in the target. This index is
available because $b+1\le i-1\le k-3$. From $s=rq$,
\[
 U_b(yq)\lesssim U_{b+1}(s).
\]
Drop $U_a(Kq)$ by bounding it by one. The ratio to
$r^{-b-1}U_{b+1}(s)$ is bounded by a constant times
\[
 K^{a-b+1}r^{b-a} y^{b-i+1}
 = (K/r)^{a-b-1}(K^2/r)y^{b-i+1}
 \lesssim y^{b-i+2}\lesssim1.
\]
If $r\ge m$, use the index zero, for which $U_0(s)=m^2/s$ by
\eqref{eq:large}. Bound the inner minimum by $m^{b+2}/(yq)$
and the outer minimum by one. The ratio to $m^2/s$ is at most
a constant times
\[
 K^{a-b+1}m^b r^{-a} y^{b-i}
 = (K/r)^{a-b-1}(K^2/r)(m/r)^b y^{b-i}
 \lesssim y^{b-i+1}\lesssim1.
\]
This proves the required comparison in every case. In particular
the estimate has used the full profile even if the final
application only needs \eqref{eq:window}.

\section{Two intermediate flats}\label{sec:two}

We finish the proof of Theorem~\ref{thm:flat}. Consider a good
pair $(J,F)$ for which heavy weights above $q\sqrt{ry}$ carry
at least $s/8$. Classify the corresponding intermediate flats by
the dimension of $L$ in \eqref{eq:L}. Some common dimension $j$
accounts for weight at least $s/(8(i+1))$. Write $W$ for the sum
of these weights. Since every weight is at most $\beta s$,
\begin{equation}\label{eq:pairmass}
 \sum_{G\ne G'}w(G)w(G')
 = W^2-\sum_G w(G)^2\ge W(W-\beta s)\gtrsim s^2 .
\end{equation}
Here the sum is over ordered pairs in this dimension class.
The condition that $G\ne G'$ will determine $F$.

\begin{lemma}\label{lem:simultaneous}
Fix $J$, two dyadic weight ranges $Kq,K'q$, and two terminal
$j$-flats $L,L'$ in $J$. Put $c=i+1-j$. The number of triples
$(F,G,G')$ of the indicated kind is $O((r/y)^c)$.
\end{lemma}

\begin{proof}
The distinct $(i+1)$-flats $G,G'$ both contain $F$, so
$G\cap G'=F$. Starting with $L,L'$, adjoin the same ordered
$c$ points of $Y\cap F$ to both spans. Before the last extension
each current span is proper in its respective intermediate flat.
Neither can contain $F$, since it contains $L$ or $L'$ and
$\spn(L\cup F)=G$, $\spn(L'\cup F)=G'$. The two forbidden
intersections with $F$ therefore remove at most $2\gamma w_Y(F)$
points. At each step there are $\gtrsim S$ choices which raise
both dimensions by one.

Each eligible triple has $\gtrsim S^c$ descriptions in this way,
and there are at most $(2s)^c$ tuples in $J$. Given a tuple, the
two spans recover $G,G'$ and their intersection recovers $F$.
This gives $O((s/S)^c)$, also for the empty tuple when $c=0$.
\end{proof}

For fixed $J$, choose $L,L'$ using \eqref{eq:outer} twice, then
apply Lemma~\ref{lem:simultaneous}. Equation~\eqref{eq:pairmass}
permits a multiplier $O(KK'/r^2)$ before summing the two ranges.
Including \eqref{eq:convert} and dividing by $Dqr^k$, the cost
apart from logarithms is at most a constant times
\begin{align}
 &\frac{Sh}{q r^k}\frac{KK'}{r^2}
   \left(\frac rK\right)^j\left(\frac r{K'}\right)^j
   \left(\frac ry\right)^c
   \delta_j(r/K,Kq)\delta_j(r/K',K'q)\notag\\
 &\qquad =
  \frac H r y^{1-c}\left(\frac r{KK'}\right)^{j-1}
      \delta_j(r/K,Kq)\delta_j(r/K',K'q).
 \label{eq:twocost}
\end{align}
The saving in this formula comes from the exponent $c$ in the
first line. Extending the two spans by independent tuples would
give $2c$ there.

Set $A_*=\min(K,K')$. Both $K,K'$ can be replaced by $A_*$
for an upper bound in the second line of \eqref{eq:twocost}.
In fact $K^{1-j}\delta_j(r/K,Kq)$ is nonincreasing in $K$,
since each term is a constant times $K^{1-j+a}U_a(Kq)$ and $a\le j-1$.
For a maximizing index $a$ of the resulting common factor we have
\[
 H\lesssim A_*,\qquad A_*^2\ge ry/4,\qquad
 U_a(A_*q)^2\le U_a(A_*q)\lesssim(r/A_*)U_a(s).
\]
This also holds for $a=-1$ since $A_*q\ge1$. After division by
$r^{-a}U_a(s)$, the second line of \eqref{eq:twocost} is thus
bounded by a constant times
\[
 y^{1-c}\left(\frac r{A_*^2}\right)^{j-1-a}.
\]
If $j\ge2$ then $j-1-a\ge1$ and the expression is $O(1)$.
If $j=1$ then $c=i\ge1$ and the exponent is nonnegative,
which also suffices.

\subsection{Conclusion of the induction}
The diagonal in \eqref{eq:cauchy} gives $D\lesssim r$ if it
contributes a fixed fraction of the lower bound. The discarded
pairs account for at most one quarter. If groups with $i=k-1$
account for a fixed fraction, one of those groups accounts for a
fraction bounded below by a reciprocal power of the logarithm.
Equation~\eqref{eq:dual} and its comparison then give
\eqref{eq:flat}. In every other case, by \eqref{eq:smallH},
\eqref{eq:onecost} and \eqref{eq:twocost} we have
\[
 D^2q\LL D q r^k\delta_k(r,s).
\]
This proves \eqref{eq:flat} for \eqref{eq:full}. The descent in
Section~\ref{sec:inter} proves the witness version, completing the
induction and the proof of Theorem~\ref{thm:flat}.

\section{Sharpness examples}\label{sec:example}

\subsection{Rich hyperplanes at the energy scale}
The power in the incidence estimate can be checked on the same
grid as the power in the energy estimate.

\begin{proposition}\label{prop:example}
For fixed $d\ge4$, let $Y=\{1,\ldots,m\}^d$ with $m$ a sufficiently
large integer. At least $c_d m^{d+2}$ different affine hyperplanes
have between $4m^{d-2}$ and $C_dm^{d-2}$ points of $Y$, with at
most one quarter of their points in any proper subflat.
\end{proposition}

\begin{proof}
Every $j$-flat has a projection onto $j$ coordinates which is
injective on that flat, by taking a nonzero minor of a basis
matrix. Hence it contains at most $m^j$ grid points.

Take $L=\lfloor m/(16d)\rfloor$ and normals
$h\in\{1,\ldots,L\}^d$ with $\gcd(h_1,h_2)=1$ and
$\max(h_1,h_2)>L/2$. There are $\gtrsim_d m^d$ such normals.
Indeed the fraction of pairs excluded by a common divisor is at
most $\sum_{j\ge2}j^{-2}<3/4$, by comparison of the tail from
$j=3$ with an integral. The pairs in the half-size square cost
at most another $1/4$. The normals are primitive and distinct
normals are not proportional.

For each such $h$ the hyperplanes $h\cdot x=t$ meeting the grid
have at most $dmL$ possible integer levels. A level contains
$O_d(m^{d-2})$ points. To see this, fix $x_3,\ldots,x_d$.
Consecutive solutions in the first two coordinates differ by
$(h_2,-h_1)$ up to sign, so only $O_d(1)$ can occur. Levels with
fewer than $4m^{d-2}$ points account for at most
$4dmL\,m^{d-2}\le m^d/4$ points in total. There are consequently
$\gtrsim_d m^2$ remaining levels for each normal. The proper
subflat condition follows from the first paragraph.
\end{proof}

For $s=4m^{d-2}$, the right side of \eqref{eq:window} with
$k=d-1$ and $n=m^d$ has order $m^{d+2}$ before logarithms.
This also shows why a count of \emph{distinct} hyperplanes,
without an additional multiplicity for normal lengths, is
appropriate in \eqref{eq:resest}.

\subsection{The planar logarithm}
In dimension two the grid lower bound gains a logarithm. Take
dyadic $R\le m/20$ and primitive positive vectors $(u,v)$ with
$R/2<\max(u,v)\le R$. As above there are $\gtrsim R^2$ choices.
Starting at a grid point in the middle third of the square,
take adjacent edges $a(u,v)$ and $b(-v,u)$ with
$1\le a,b\le m/(10R)$. All four points are in the grid. Each
range gives $\gtrsim m^4$ ordered rectangles, and the first edge
recovers the primitive vector and the range. Summing gives
$E(Y)\gtrsim m^4\log m$, matching Proposition~\ref{prop:entropy}
up to constants. For $d\ge4$ the arguments above determine the
optimal power of the cardinality and leave open the removal of
the logarithmic loss in general.

\end{document}